\documentclass{amsart}
\usepackage[a4paper,hmargin=0.98in,vmargin=0.94in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\usepackage{longtable,array,calc}

\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\F}{\mathbb F}

\newcommand{\G}{\mathbb G}

\title[Threefold sums on a cyclotomic torus]{Threefold Sums on a Cyclotomic Torus\\and the Separation of Critical Values}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{25 December 2026\quad Preprint}
\hypersetup{pdftitle={Threefold Sums on a Cyclotomic Torus and the Separation of Critical Values},pdfauthor={C. M. Hong},pdfsubject={Cyclotomic torus, finite fields, monodromy, critical values, additive bases}}
\begin{document}
\begin{abstract}
Let $H$ be the subgroup of order $p^2-p+1$ in $\mathbb F_{p^6}^{\times}$. We study the targets missed by a union of $m$ sets $d+aH+bH+cH$. The ordered sum map has generic degree twelve. For sufficiently large primes the omitted proportion is at least $3^{-m}-O(C^{m+1}p^{-1/2})$ in the range $p>C^{m+1}$. The argument distinguishes the three cosets by the leading terms of critical values at infinity. For any fixed finite set of distinct integer exponents and a generic common ratio we compute the joint action on decompositions modulo permutations of identical summands. For five exponents the ten sums with distinct slots have limiting omission fraction $D_{12}^{10}$, where $D_{12}$ is the fraction of derangements on twelve letters. We recover the internal permutations of repeated slots from boundary divisors. For column-specific random dilations of a common pattern we derive a joint omission law, a short-seed version and a Poisson limit on symmetry orbits. For five exponents in the generic common-ratio model the limiting fraction missed by all thirty-five descriptions is approximately $8.99742\cdot10^{-10}$.
Lean~4 verifies the classification of the twelve valuation patterns and the deduction of the group product from prescribed sign lifts and kernels.
\end{abstract}
\maketitle
\enlargethispage{3pt}
\section{The question}
Let $K=\F_{p^6}$, $h=p^2-p+1$, $H=\{x\in K^*:x^h=1\}$ and identify the additive group of $K$ with $\F_p^6$. A description is an unordered triple of multiplicative cosets of $H$, with repetitions allowed, and an additive offset $d\in K$. It represents
\[
 d+aH+bH+cH.
\]
Take $m$ distinct descriptions and let $Z$ count the targets outside their union. All implied constants below are absolute unless indicated. Write $E_3$ for the number of ordered equal-sum pairs of triples.

\begin{thm}\label{main}
There is an absolute constant $C>1$ such that for every integer $m\ge1$, every prime $p>C^{m+1}$ and every list of $m$ distinct descriptions over $K$,
\[
 Z=\rho p^6+O(C^{m+1}p^{11/2}),\qquad \rho\ge 3^{-m}.
\]
Here $\rho$ is the fraction of a joint arithmetic Frobenius coset fixing no ordered solution in any of the descriptions, as specified in Section~\ref{count}. For any fixed $m$ the lower bound is positive uniformly in the choices. For a sufficiently small absolute $c>0$ and $m\le c\log p$ one has $Z\ge \tfrac12 3^{-m}p^6$.
\end{thm}
For $k$ multiplicative cosets or their additive translates take $m\le\binom{k+2}{3}$. In particular a covering union requires $k\gg(\log p)^{1/3}$. A fixed union misses a positive fraction even after $o(p^2)$ arbitrary additions, since each such point occurs in at most $3(kh+o(p^2))^2$ triples. The theorem gives an expression for the density for each choice of data. Theorem~\ref{prog} below evaluates a quotient of the joint group for most five-term progressions. For $k=5$ the general estimate guarantees only $3^{-35}$ when all descriptions are used. Complete coverage at small primes is compatible with it.

\paragraph{Two different counts.}
An ordered decomposition remembers which summand occupies each slot. Suppose the first two cosets coincide. Frobenius can interchange the first two entries of a decomposition while fixing its class modulo the interchange. A rational ordered triple always gives a rational class, but this example explains why the converse needs proof. In Section~\ref{exponents} we use a quotient with no fixed class only as a sufficient condition for omission. For three distinct slots there is no interchange to divide out.

The range of the estimate follows by dividing the error by $3^{-m}p^6$. The resulting ratio is $O(C(3C)^m p^{-1/2})$, which tends to zero for $m\le c\log p$ when $c<1/(2\log(3C))$. This choice also ensures $p>C^{m+1}$ for large $p$.

\paragraph{Proof strategy.}
The split coordinates describe a surface over the algebraic closure. To count rational points, one must return to the original Frobenius action. We first separate one branch for each description by comparing critical values. We then exclude escaping triples above its generic point. This gives a transposition in an action on equivalence classes of decompositions. The lower bound only uses this quotient action. Computing the limiting constants requires lifting to ordered solutions, because a rational orbit need not contain a rational point.

\section{Split coordinates and critical points}
The split equations and the geometric arguments through the fold calculation also apply in characteristic zero with nonzero slot coefficients. The pole-label test for equality of cosets uses the finite-field parametrization. The two norms to the cubic and quadratic subfields have common kernel $H$ on rational points, since
$\gcd(p^3+1,p^4+p^2+1)=h$. Over the algebraic closure, number embedding coordinates from zero through five. Pair each even coordinate with its opposite, three positions away. Write the even exponents as $e_i=0,2,4$ and take $e_i+3$ modulo six. For a representative $a$ set
\[
 A_i=a^{p^{e_i}},\quad B_i=a^{p^{e_i+3}},\quad
 X_a(t)=(A_i t_i,B_i/t_i)_{i=1}^3,\qquad \prod_i t_i=1.
\]
Indeed the cubic norm imposes the three pair products and the quadratic norm imposes the two triple products, one redundant. These equations describe a smooth closed surface isomorphic to $\G_m^2$, defined over $\F_p$ in the original coordinates. Its rational points are precisely $aH$.

For independent coefficients $U_i,V_i$ the linear functional on this surface has value
\[
 f=\sum_i(U_iA_it_i+V_iB_i/t_i).
\]
At a critical point its three logarithmic derivatives before imposing the product relation coincide. A generic numerical normal makes it difficult to tell which slot contributed a critical value. Instead we mark the three reciprocal terms with one variable $\tau$. At the resulting poles the three different denominators will record the three cosets separately. More precisely, replace $V_i$ by $\tau V_i$ and use the $\tau$-adic valuation, normalized by $\operatorname{ord}(\tau)=1$. We retain $\tau$ as an indeterminate throughout the comparison. No limiting process in a finite field is required. With $w_i=U_i A_i t_i$, $P=\prod_i U_i A_i$ and $b_i=U_i V_i A_i B_i$ the equations are
\begin{equation}\label{critical}
 w_i-\tau b_i/w_i=\lambda,\qquad \prod_i w_i=P .
\end{equation}
The substitution embeds the generic coefficient field in the Laurent series field with independent $U,V$. We work over an algebraic closure of its coefficient field. The additive offset contributes only a linear function, regular in $\tau$.

\begin{lem}\label{six}
For $p>3$ each surface has six simple critical points at the generic normal. Three critical values are regular under the substitution. For each $i$ there is exactly one further point, with value
\[
 -\tau^{-1}c_i(a)\,U_jU_k/V_i+O(1),\qquad
 c_i(a)=\frac{A_j A_k}{B_i},\qquad \{i,j,k\}=\{1,2,3\}.
\]
For each fixed $i$, equality $c_i(a)=c_i(a')$ is equivalent to $aH=a'H$.
\end{lem}
\begin{proof}
If $\lambda$ has nonnegative valuation the quadratic equations make all $w_i$ integral, hence units by their product. At $\tau=0$ the three $w_i$ equal $\lambda$ and $\lambda^3=P$. All three solutions lift uniquely and simply, since $3\lambda^2\ne0$.

If $\lambda$ has valuation $-d<0$, each $w_i$ has valuation either $-d$ or $1+d$ by its equation. Indeed the two summands have valuations $e$ and $1-e$ for $e=\operatorname{ord}(w_i)$, and equality of these two numbers would give a positive valuation. If $k$ entries have valuation $-d$, the product constraint gives
\[
             -kd+(3-k)(1+d)=0 .
\]
The cases $k=0,1$ give positive left sides and $k=3$ a negative one. Hence $k=2$ and $d=1$. For small index $i$ write $w_i=\tau^2 u$, $w_j=v/\tau$, $w_k=z/\tau$, $\lambda=L/\tau$. The residue equations are
\[
 -b_i/u=L,\quad v=z=L,\quad uvz=P.
\]
They give $L=-P/b_i$ with invertible Jacobian, by elimination of $u,v,z$ leaving $-b_iL=P$. Hensel lifting gives exactly one simple solution for each $i$, also after passage to a ramified extension. The value is $\sum(2w_i-\lambda)$, with leading coefficient $L$. This proves the formula. These cases exhaust geometric solutions, since they apply over any finite extension containing the coordinates.

Finally for $r=a/a'$ write $s=r^{1+p^2+p^4}$ and $t=r^{1+p^3}$. Equality means $s=t^{p^{e_i}}$. The common element belongs to $\F_p^*$, so $s=t$. By taking the total norm of $r$ one has $s^2=t^3$, forcing $s=t=1$. The converse follows directly.
\end{proof}

\section{One branch for each description}
Choose the pole of index 1 on the first slot, index 2 on the second, and index 3 on the third. Denote the resulting sum of critical values including the offset by $g$. It is a locally algebraic homogeneous function of degree one in the original normal coordinates.
\begin{lem}\label{branch}
The Hessian of $g$ has generic rank five. Equality of $g$ with any sum of three critical values, including its offset, forces the same description and the same contacts up to permutation of identical slots.
\end{lem}
\begin{proof}
In the scaled normal variables $(U,V)$ the coefficient of $\tau^{-1}$ in $g$ is
\[
 Q=-\sum_i c_i(a_i) U_jU_k/V_i=\sum_i Q_i .
\]
Derivation commutes with taking these Laurent coefficients by the simple lifting just proved. For linear increments put $u_i=dU_i/U_i$, $v_i=dV_i/V_i$. The Hessian form of $Q$ is
\[
 2\sum_i Q_i(v_i-u_j)(v_i-u_k).
\]
To compute its rank, use the invertible change $v'_i=v_i-(u_j+u_k)/2$. Then the form splits into
\[
 2\sum_i Q_i(v'_i)^2-\tfrac12 u^{\mathsf T}Du,\qquad
 D=\begin{pmatrix}
 Q_2+Q_3&-Q_3&-Q_2\\
 -Q_3&Q_1+Q_3&-Q_1\\
 -Q_2&-Q_1&Q_1+Q_2
 \end{pmatrix}.
\]
The first part has rank three since each $Q_i$ is nonzero. The vector $(1,1,1)$ is in the kernel of $D$. Deleting its last row and column gives determinant
\[
 (Q_2+Q_3)(Q_1+Q_3)-Q_3^2=Q_1Q_2+Q_2Q_3+Q_3Q_1 .
\]
Multiplication by $V_1V_2V_3$ gives a sum of three nonzero multiples of three distinct $V_i$, so this cofactor cannot vanish identically. Thus the rank is $3+2=5$. Some five-row minor of the full Hessian in scaled coordinates therefore has a nonzero coefficient of $\tau^{-5}$. The scaling is an invertible linear change for $\tau\ne0$. Homogeneity supplies the null vector.

For equality the three distinct pole monomials must all occur. Three slots leave exactly one occurrence of each. The coefficient at index $i$ recovers its coset by Lemma~\ref{six}. For the same coset, changing representative only reparametrizes the identical embedded surface, and uniqueness of that outer critical point identifies its value to all orders. Subtraction then identifies the offsets. This comparison is valid for any other solution over the same generic normal, by extending the chosen valuation to a field containing both sets of coordinates.
\end{proof}

We next justify that the critical value defines a genuine branch divisor. Work over the algebraic closure. The generic solutions in Lemma~\ref{six} are separable, so on a finite separable extension of the normal field we may differentiate. Write $Y$ for the sum of the three contact points and the offset. Differentiating $g$ gives $Y$ since the terms involving differentials of the points are killed by the normal. Thus $Y$ has differential of rank five. It depends on at most five parameters because common rescaling of the normal fixes the contacts locally, equivalently the incidence is pulled back from projective normal space. Its image closure $B$ is an irreducible hypersurface with the given generic projective normal. In particular its normals are dense in $\mathbb P^5$.
Here the rank computation takes place after the scalar
extension $V\mapsto\tau V$, with $\tau$ held fixed. This is
invertible over the enlarged coefficient field. The image of
the selected irreducible incidence component has dimension at
least five because the differential factors through the tangent
space of the reduced image at its smooth generic point. The
ground field is perfect. Its conormal therefore has dimension
five and is generically separable over the projective normal
space. In fact the chosen incidence is separable over that
space by Lemma~\ref{six}, and the conormal field is intermediate. More explicitly, the
projective incidence maps to the graph of the Gauss map on the
smooth part of $B$, since the normal annihilates the five-dimensional
image of the differential. Both spaces have dimension five.
This supplies the field inclusions and the generic finiteness.

Write $J$ for the six-by-six differential of the addition map at this triple, and $L$ for the block diagonal Hessian of the normal functional in the six local parameters. To see invertibility, write the infinitesimal changes in each
slot as $\xi_i=dt_i/t_i$ with $\sum_i\xi_i=0$. A null vector
of the constrained Hessian would satisfy
$(w_i+\tau b_i/w_i)\xi_i=d\lambda$ for all $i$, since the
annihilator of this plane consists of constant vectors. These
are exactly the linearized equations of Lemma~\ref{six} at
fixed normal. Simplicity forces $\xi=0$. Implicit differentiation gives $dY=-JL^{-1}J^{\mathsf T}$. Since the normal kills $J$, it follows that $J$ has rank five. If $v$ generates its kernel, the form $v^{\mathsf T}Lv$ is nonzero. Indeed otherwise $Lv$ belongs to the image of $J^{\mathsf T}$ and there would be a second null vector of $dY$ independent of the normal.

Use five independent output coordinates as local parameters and complete them by a sixth source parameter $z$ along the kernel. In these formal coordinates choose the normal functional as last output $F$. The
second derivative of the coordinate change contributes zero
because the functional is stationary. Thus $F$ has $F_z=0$ and $F_{zz}\ne0$ at the point. The implicit function theorem gives a unique critical section $z=z_0$ in the completed ring. Subtract the critical value of $F$ along that section. The result is $(z-z_0)^2$ times a unit, with square root of the unit after strict henselization and completion. Thus the map is dominant, generically separable and has a simple fold, with ramification index two. All descriptions have such a fold. In particular their generic ordered degrees are absolutely bounded by a constant $D_{\rm deg}$ by affine B\'ezout using the fixed surface equations.

\section{Boundary and inertia}
\begin{lem}
For every description the locus of finite limits with an escaping entry is contained in a closed set of dimension at most five, none of whose hypersurface components has dense normals.
\end{lem}
\begin{proof}
Work over an algebraically closed field. Embed each source
surface by the six affine coordinates of Section~2 and take its
closure in $\mathbb P^6$. In the product of the three closures
with the affine target let $\Gamma$ be the reduced closure of
the graph. Projection to the target is proper. The original
graph is the open part where all three entries are affine,
since the embedded surfaces are closed there. Its complement
$\partial\Gamma$ has dimension at most five by irreducibility
of the six-dimensional graph. In particular the image $E$ of
$\partial\Gamma$ is closed of dimension at most five.

\emph{One escaping entry suffices.}
Choose any closed point of $E$ and a closed boundary point over
it. Apply \cite[Tag 054F]{Stacks} to the specialization from
the generic point of $\Gamma$ to this point. This gives an arc
over a DVR, possibly with an enlarged residue field. In one
escaping entry write $t_3=(t_1t_2)^{-1}$. The six exponents
in the first two variables are the vertices
$\pm(1,0),\pm(0,1),\pm(1,1)$. Some coordinate has a pole,
since otherwise the limit in this factor would be affine.
Let $b>0$ be the maximal pole order. Its face is a vertex
or two adjacent vertices. Each vertex is primitive and adjacent
vertices form a lattice basis.

Select a maximal vertex $v$ and an integer vector $r$ with
$\langle v,r\rangle=1$ and pairing zero with the other maximal
vertex if present. For any ground-field scalar $c$ and
uniformizer $\pi$, replace $t_i$ by $t_i(1+c\pi^b)^{r_i}$
for $i=1,2$, restoring the product relation. A scaled monomial
$m_w$ changes by
\[
 m_w\big((1+c\pi^b)^{\langle w,r\rangle}-1\big).
\]
At $v$ its residue is $c$ times the nonzero residue of
$\pi^b m_v$. At a second maximal vertex it vanishes identically.
At any other vertex the change has strictly positive valuation,
also for negative pairings since the multiplier is a unit.
This uses no division by $b$. All old principal parts are
unchanged, so any cancellation with the two untouched entries
persists. The new total is integral and the chosen entry still
has a pole. Properness supplies a boundary point at its limit.

\emph{A fixed direction on a component.}
Varying $c$ gives infinitely many points of a coordinate line
in the base change of $E$. Substitution into the equations of
$E$ proves that the entire line through the original point is
in $E$ over the ground field. For each coordinate vector $e_j$,
the condition $x+\mathbb A^1e_j\subset E$ is closed in $x$
by equating all coefficients in the line parameter. The six
closed conditions cover all closed points, hence all of $E$.
An irreducible component $C$ lies in one of them. The closure of
$C+\mathbb A^1 e_j$ is irreducible, contained in $E$ and contains
$C$. Maximality gives equality with $C$. Thus every smooth
normal of $C$ annihilates $e_j$.

\end{proof}

\paragraph{Finiteness over the chosen divisor.}
Let $B$ be the hypersurface selected in Section~3. It cannot
lie in $E$ for any description. Otherwise equality with a
five-dimensional component would contradict density of the
normals of $B$. For each graph the inverse image of $B$ is a
proper closed subset by dominance. A positive-dimensional
generic fiber over $B$ would give a subset of dimension at
least six in that inverse image. By upper semicontinuity for
proper maps \cite[Tag 0D4I]{Stacks}, remove the closed locus of
positive-dimensional fibers, as well as $E$. The remaining
proper quasi-finite map is finite \cite[Tag 02LS]{Stacks} and
its source is open in the smooth original graph. Intersect
these target neighborhoods for the finite list.

\paragraph{Every residue embedding counts.}
Work in characteristic zero or in characteristic $p>D_{\rm deg}$, with
$D_{\rm deg}$ the uniform degree bound of Section~3. Localize at the
generic point of $B$. Its local ring is a DVR. The finite
source algebra is torsion-free by dominance and integrality,
hence free. Its localizations at primes $P$ over the closed
point are DVRs by normality and dimension one. If $e_P,f_P$
are the ramification index and residue degree, reduction
modulo a uniformizer gives
\[
             \sum_{P}e_P f_P=\text{generic ordered degree}.
\]
Each local summand contributes $e_P$ successive quotients of
residue dimension $f_P$. Thus the residue extensions are
separable, since a nontrivial inseparable degree in positive
characteristic is at least $p$. Strict henselization separates
all $f_P$ embeddings.

On the corresponding reduced source divisor, separability gives
generic differential rank five. If $e_P>1$, the pullback of a
local equation of $B$ is a unit times the $e_P$th power of a
local parameter, so its differential vanishes on the divisor.
The full image of the differential is then exactly the tangent
hyperplane to $B$. If $e_P=1$, the transverse differential is
nonzero and the map is unramified. In the ramified case each
slot is critical for the same normal, and the sum of critical
values, with offset, is the pairing with the same target.
Because the conormal projects dominantly and generically
finitely to projective normal space, all comparisons take place
over a common algebraic closure of the generic normal field.
Here is why the choice of embedding does not restrict this
argument. Normalize one nonzero coordinate of the projective normal
and write $F_0$ for the resulting normal function field over the
algebraically closed ground field. The contacts are separable over
$F_0$. The collection of candidate tuples with their critical sums
is stable under $\operatorname{Gal}(F_0^{\rm sep}/F_0)$, since all
slot coefficients and offsets are in the ground field. If a conjugate
of the selected tuple admits a competitor, applying the inverse
automorphism gives a competitor for the original tuple. By
Lemma~\ref{branch} it differs only by permuting equal slots.
These permutations commute with conjugation. Thus uniqueness holds
at every embedding, without requiring that the chosen pole pattern
itself be invariant or that the Gauss map have degree one. To read the index at each of them, use the completed coordinates
of Section~3. At the generic point the first five outputs
parametrize the critical image locally. Subtracting its critical
value from the sixth output gives a local equation of $B$,
since its derivative in the last output is one. In the source
its pullback is a unit times $(z-z_0)^2$. The parameter $z-z_0$
cuts out the reduced critical section. The order of vanishing
is therefore two. Passing to a separable residue extension
and completing preserve this order. Permuting equal slots
is an isomorphism over the target, so the same computation
applies at each residual ordering.

\paragraph{Which ordered sheets move.}
Let $R$ be the strictly henselian target DVR with uniformizer
$q$. Its finite source algebra splits into local factors.
The local factors remain DVRs under strict henselization
by the unramified local base change, and their residue fields
now equal the base residue field. Their ranks are their indices.
A rank-one factor is trivial. In a rank-two factor write
$q=u z^2$ with $u$ a unit. The residue characteristic differs
from two, so Hensel's lemma gives a square root of $u$. Thus
all ramified factors split over the \emph{same} quadratic
extension obtained by adjoining $\sqrt q$.

Let $P_0$ permute the identical slots. The selected residual
points form one free $P_0$-orbit. Indeed the three outer
contacts in equal slots differ, and every equal-slot diagonal
has image of dimension at most four. There are exactly
$2|P_0|$ generic sheets reducing to that orbit. They form two
free orbits of size $|P_0|$, each containing one sheet at each
residual point. The quadratic involution exchanges the two
sheets at each point, hence exchanges these two orbits and
fixes every other ordered sheet in the list. Extending this
involution to a separable closure and restricting to the joint
splitting field gives the asserted geometric inertia element.
On quotient sheets it is a single transposition supported
on the chosen description.

\section{Counting omitted targets}\label{count}
Let $G$ be the arithmetic group on the ordered geometric fibers over the rational function field of the target and $G_0$ its geometric subgroup. Let $\mathcal F$ be the coset inducing $p$-power Frobenius on the constant field. Define $\rho$ using the ordered fibers, since an unordered rational decomposition may have nonrational entries. Derangement on the quotient is sufficient for derangement on the ordered set.

We apply the block averaging argument of \cite[Lemma~5.1]{H} to the quotient actions. On each quotient form the graph of transpositions obtained by conjugating its separate inertia element by $G$. The geometric subgroup is normal and transitive on each quotient by geometric irreducibility of the source. Thus its graph has no isolated vertices and the components are equal sized. The conjugate transpositions generate the full symmetric group independently on each component and on each description, by the spanning-tree generators. This product acts in the quotient image of $G_0$. For a fixed coset element, averaging by the product gives probability at least $3^{-J}$ of no quotient fixed points, where $J$ counts all setwise fixed components. Indeed a moved component gives no fixed points and each fixed one of size $b\ge2$ contributes the derangement fraction $\sum_{i=0}^b(-1)^i/i!\ge1/3$. For a uniform element of $\mathcal F$ each description fixes one component on average by geometric transitivity, even when its permutation is correlated with the others. More explicitly, for a component $U$ in a system of $a$ components and fixed coset representative $\sigma$, the condition $\sigma g U=U$ holds for a fraction $1/a$ of the geometric group by orbit--stabilizer. Summing over $U$ and then over descriptions gives $\mathbb E J=m$. Averaging over the independent within-component permutations preserves the uniform coset measure. Jensen's inequality therefore yields
\[
 \rho\ge\mathbb E(3^{-J})\ge 3^{-\mathbb E J}=3^{-m}.
\]
The transitivity calculation uses no independence between the permutations of different systems of components.

\subsection*{An exact expression using finite configurations}
For description $i$ let $n_i\le D_{\rm deg}$ be its ordered degree. Let $Y_{\boldsymbol j}$ parametrize a common target and lists of $j_i$ pairwise distinct ordered solutions within each description, with $0\le j_i\le n_i$. Let $b_{\boldsymbol j}$ be the number of geometric irreducible components dominating the target that are fixed setwise by arithmetic Frobenius. Then
\[
 \rho=\sum_{\boldsymbol j}
 \frac{(-1)^{\sum j_i}b_{\boldsymbol j}}{\prod_i j_i!}.
\]
Indeed, over the generic point these components are the geometric group orbits on ordered lists. Averaging fixed lists over the coset gives one on each stable orbit and zero on the others. Inclusion-exclusion on fixed sheets proves the formula. This avoids guessing independence or a Poisson law.

\subsection*{Uniform errors}
Here are details to control the dependence on $m$. For each description delete a hypersurface of bounded degree in the target so its map becomes finite \'etale of constant degree. The bound is uniform since the boundary, the critical locus and their image closures are given by a fixed number of variables and equations of bounded degree. More explicitly, embed the projective factors by Segre coordinates, homogenize the graph equations and keep the closure of the open graph among the irreducible components. Use the sum of degrees of geometric components and the affine
B\'ezout inequality $\deg(V\cap W)\le\deg V\deg W$
\cite{Heintz,CM}. Thus on each of a fixed number of affine charts
the graph components and their boundary sections have bounded
degree. To project a component to the target, cut its image
closure of dimension $r$ by $r$ general affine hyperplanes.
If the closure has degree $d$, these cuts meet it in $d$
distinct points of the image, since the image contains a dense
open subset. Pulling back
the cuts leaves at least one component over each of these
distinct points, and the linear cuts do not increase the sum
of degrees. This bounds the degree of the image closure. The same argument applies to the critical equations on the affine graph, using the Jacobian minors of defining equations on smooth charts. Each image has dimension at most five and lies in a hypersurface of bounded degree by linear projection to dimension one above its own. Take products over these finitely many loci and their split-chart
conjugates. To descend the resulting equation, use original
target coordinates and the full Galois-stable union of bad
loci. Every coefficient conjugate of an equation vanishing on
that union vanishes there. Expanding in a prime-field basis of
a finite coefficient field gives prime-field equations of the same
degree bound by trace duality. Keep a nonzero one. No generic
linear projection over the prime field is needed. Properness off the boundary and the absence of critical points now give the assertion. The product of all deletions has degree $O(m)$ and costs $O(mp^5)$ targets.

On the remaining open set all list spaces are finite \'etale, so their geometric components dominate, have dimension six, and are disjoint. For a list of length $J=\sum_i j_i\le D_{\rm deg}m$ count
components before removing the diagonals and bad targets.
In the six split coordinates of each slot, three quadratic pair
products and one cubic product of the positive coordinates
cut out the surface. The nonzero pair products make the other
cubic redundant. For each recorded solution the three slots
therefore cost at most $(2^3\cdot3)^3$ in degree. Its six linear
sum equations cost no additional factor. If $\mathcal C$ is the
set of retained component closures, repeated affine B\'ezout gives
\[
 \sum_{W\in\mathcal C}\deg W
       \le 24^{3J}\le (24^{3D_{\rm deg}})^m.
\]
Indeed restricting to an open keeps or discards whole component
closures. Write $d_0$ for the uniform bound on one target deletion
degree. On a retained component each forbidden equality is
contained in a proper linear section, using a coordinate of the
difference that does not vanish identically there. Thus the
discarded points on all these closures cost at most
\[
 \left(md_0+\sum_i\binom{j_i}{2}\right)24^{3J}p^5
 \le C_1^{m+1}p^5.
\]
Here we used the elementary degree bound for sets of dimension
at most five. The estimate holds also for sections over the
algebraic closure, by induction slicing at prime-field values
of a nonconstant coordinate on each positive-dimensional component.
A rational point on the open lies on a Frobenius-stable component. For each such component of degree $\Delta$, Cafure and Matera \cite[Theorem 7.1]{CM} give error at most
\[
 (\Delta-1)(\Delta-2)p^{11/2}+5\Delta^{13/3}p^5
\]
from $p^6$ when $p>14\Delta^2$. These conditions and errors are absorbed into $C^{m+1}$. Summing the list counts with the displayed inclusion-exclusion coefficients, of absolute sum at most $e^m$, proves Theorem~\ref{main}. Choose $c$ with $c\log(3C)<1/2$ and shrink it if necessary.

\paragraph{The coefficient restriction.}
The six equations of an addition fiber do not have independent coefficients. The general-system results of Esterov \cite{Es} give useful context for the monodromy question. A count for independent coefficients alone need not persist on this restricted family. We therefore count directly with the prescribed coefficients.

\section{The generic degree}
\begin{thm}\label{twelve}
For every description the ordered generic degree is twelve in characteristic zero or greater than three. The same count holds for the orbit map obtained by dividing the three inputs and their sum by the common action of the torus, after subtracting the offset. Quotienting the ordered map by permutations of identical slots gives degrees $12,6,2$ for three distinct, two equal, and three equal cosets respectively.
\end{thm}
\begin{proof}
We will show that the six pole equations select exactly twelve valuation patterns, each giving a single simple point.

\paragraph{A target with six simple poles.}
Subtract the offset and write $t_{si}$ for direction $i$ of
slot $s$, with $\prod_i t_{si}=1$ for each $s$. Keep all
coefficients $A_{si},B_{si}$ fixed and nonzero. Over their
field choose six independent constants $P_i,Q_i$, and embed
the generic target field in a Laurent series field by specifying
\[
 \sum_s A_{si}t_{si}=P_i/u,\qquad
 \sum_s B_{si}/t_{si}=Q_i/u \quad(1\le i\le3).
\]
Here $u$ is a uniformizer and the residue field may be taken
algebraically closed. The six right sides are algebraically
independent. Dominance and generic separability were proved in
Section~3, so the degree is the number of geometric solutions
after this field extension.

\paragraph{Excluding larger poles.}
For any solution, let $v_{si}$ be the valuation of $t_{si}$,
normalized by $\operatorname{ord}(u)=1$. Each row sums to zero.
Each column has minimum at most $-1$ and maximum at least $1$.
If the minimum is below $-1$ it occurs twice, by cancellation
in the first equation. If the maximum exceeds $1$ it occurs
twice by the second equation. Both cannot occur in one column.
Thus, up to permuting entries within a column for purposes of
listing its values, the only possibilities are
\[
 (-1,w,1)\quad (|w|\le1),\qquad
 (a,a,-1),\qquad (-a,-a,1)\quad (a>1).
\]
Call the last two types large, with positive and negative sign
respectively. Their column sums have magnitude greater than one.
We rule them out by the number of large columns.
\begin{enumerate}
\item If just one is large, negate all entries if necessary
to make it positive. Each of the two rows with entry $a$
needs two strictly negative entries in the remaining columns.
Their maxima $1$ must then both occur in the row containing
$-1$, which violates the row sum.
\item If two are large they have opposite signs, since the
three column sums add to zero. The $-1$ in the positive large
column must be paired with the $1$ in the negative large column,
as the third column is bounded. Hence the third entry on this
row is zero. The other two rows agree in their large columns
and need equal third entries, whereas these entries are $1,-1$.
\item If all three are large, two have the same sign. Up to
negation take two positive and one negative. In the row
containing the $1$ of the negative column, the other entries
cannot sum to $-1$. Each is $-1$ or strictly greater than one.
\end{enumerate}

\paragraph{Counting and lifting.}
There are at least six entries of absolute value one, but no
row can have three since three signs do not sum to zero. Each
row therefore contains two, necessarily opposite, and its last
entry is zero. Every column also contains each of $-1,0,1$
once. The $-1$ positions form a permutation matrix and the
$1$ positions a disjoint one. There are $3!\cdot2=12$ choices.

For a fixed choice write $t_{si}=u^{v_{si}}z_{si}$. Multiply
the six output equations by $u$ and retain the three row products
$\prod_i z_{si}=1$. On reduction, the unique $-1$ in column
$i$ gives $A_{si}z_{si}=P_i$, and the unique $1$ gives
$B_{si}/z_{si}=Q_i$ in its own row. These determine six units.
The three products determine the remaining three, one per row.
This is a triangular system with nonzero diagonal derivatives.
Hensel's lemma supplies exactly one lift, also after any finite
ramified extension. Conversely every geometric solution lies in
such an extension and has one of the listed valuations.
This proves the degree without varying the slot coefficients.

For the orbit version restrict to the open target with all six coordinates nonzero, on which the common torus acts freely. Normalize the third slot parameter to the identity. To recover an ordered lift over a specified generic target, multiply the normalized triple by the unique common torus element carrying its sum to that target. This identifies the generic geometric fibers. Repeated-slot permutations act freely away from the diagonals, which have image dimension at most four. This yields the three quotient degrees.
\end{proof}

\section{Fixed sets of exponents}\label{exponents}
Write $D_n=\sum_{j=0}^n(-1)^j/j!$. The distinction between a quotient sheet and an ordered sheet matters even after determining the geometric groups.

\begin{thm}\label{prog}
Fix a set \(I\) of \(k\ge3\) distinct integers. For all sufficiently large primes \(p\), outside a set of \(O_I(p^5)\) choices \(g\in\F_{p^6}^*\), take the cosets \(g^iH\) for \(i\in I\). On quotient sheets modulo permutations of identical slots the joint geometric group of all zero-offset descriptions is
\[
 S_{12}^{\binom{k}{3}}\times S_6^{k(k-1)}\times S_2^k .
\]
The fraction missed by the descriptions with three distinct cosets is
\(D_{12}^{\binom{k}{3}}+O_I(p^{-1/2})\). For the full list the ordered omission coefficient in Theorem~\ref{main} satisfies
\[
 D_{12}^{\binom{k}{3}}D_6^{k(k-1)}2^{-k}\le \rho\le D_{12}^{\binom{k}{3}}.
\]
For \(I=\{0,1,2,3,4\}\) there are ten distinct-slot descriptions, twenty with a repeated pair and five with all slots equal.
The leading constant for the ten distinct-slot descriptions is approximately $0.00004540$. The lower bound for the full list is approximately $2.95\cdot10^{-15}$.
\end{thm}

\begin{proof}
We first work in characteristic zero with six independent split parameters $c_i$ over an algebraically closed field $k$. In each row the slot coefficients are powers of $c_i$. The rank, boundary and simple fold arguments above apply. In particular the three pole labels at positive index $j$ are powers of $R_j$, the product of the two other positive row parameters divided by the parameter of the opposite row. Each $R_j$ is a nonconstant Laurent monomial in independent
parameters and has infinite multiplicative order. Thus its
powers indexed by $I$ are distinct. This is precisely the
separation needed in Lemma~\ref{branch}. The rank computation
and the boundary perturbation require only nonzero coefficients.
For specialization exclude the zeros of $R_j^{i-i'}-1$ for all
$j$ and all distinct $i,i'\in I$, clearing Laurent denominators. Thus every description supplies a separate transposition on the quotient, including in the group with the parameter field algebraically closed. To obtain the full product it suffices to show double transitivity for each quotient over $k(c,y)$, with target $y$. Indeed the geometric subgroup is normal there. Conjugating a separately supported transposition by elements moving its pair to arbitrary pairs gives all separately supported transpositions in that subgroup.

\paragraph{Distinct slots.}
Scale the target row to remove the smallest exponent and divide the remaining two exponents by their gcd. This last step replaces each parameter by a power, which does not change the assertion after closing the parameter field. We prove the geometric assertion separately for each such reduced system before making this base change. Its coefficients have the form $(1,c_i^a,c_i^b)$ with $1\le a<b$ and $\gcd(a,b)=1$.

Consider two ordered solutions $x,x'$ in the split six-dimensional source. In each row $i$ the parameter $c_i$ must satisfy
\[
 d_{1i}+d_{2i}c_i^a+d_{3i}c_i^b=0,
\]
where $d_{si}$ is the difference of the two evaluated monomials in slot $s$. These equations determine the pair incidence, since the first solution specifies the target. We show that the incidence has just one component dominating the space of distinct pairs of source points. For background on general sparse systems see Esterov \cite{Es}. Here the coefficients within each row are constrained.

Write $t'_{sj}=r_{sj}t_{sj}$ in the three positive directions, the product over $j$ being one for both $t$ and $r$ in each slot. Work over the field of the independent ratios. In row $j$, $d_s=t_{sj}(1-r_{sj})$. In the opposite row replace $t,r$ by their inverses. For either row, $u=d_2/d_3$ and $v=d_1/d_3$ are independent variables and the whole pair field is purely transcendental over the ratio field with $u,v$ adjoined. Indeed the three $t_{sj}$ of a fixed direction extend to independent coordinates, and one can retain $t_{3j}$ and solve for the other two.

The polynomial $z^b+uz^a+v$ has group $S_b$ over this field. It is irreducible by the degree $b$ of the rational function $z\mapsto-z^b-uz^a$ over the field containing $u$. Each nonzero critical point is simple, and the critical values there are distinct since exponent $a$ is coprime to $b-a$. This gives transpositions. To see that they generate enough permutations for arbitrary \(b\), pass to an algebraic closure of the coefficient field of \(u\) and vary \(v\). The polynomial map remains of degree \(b\), so the geometric group is transitive. Join two sheets by an edge for each conjugate of a nonzero finite branch transposition. Its components form a transitive block system. The cover of the \(v\)-line on the components can ramify only at zero and infinity, since all other inertia acts trivially there.

If there are \(e\) components, let \(n_0,n_\infty\) count geometric points above these two values on the smooth projective component cover. Riemann--Hurwitz in characteristic zero gives
\[
 2g-2=-2e+(e-n_0)+(e-n_\infty)=-n_0-n_\infty .
\]
Both counts must be one. But the fiber above zero of the original map contains \(b-a\) simple nonzero roots. Inertia fixes such a sheet and hence fixes its component. A single point over zero in the component cover means that inertia acts transitively there. It follows that \(e=1\). The transpositions of a connected graph generate \(S_b\), proving the claim over the original field as well. This argument is carried out separately for each of the finitely many reduced pairs determined by \(I\).

\paragraph{Separating the six row equations.}
For a nonzero multiple root, elimination of $z$ gives
\[
 d_2^b/(d_1^{b-a}d_3^a)=K_{a,b},
 \qquad K_{a,b}=(-b/a)^b(a/(b-a))^{b-a}.
\]
Indeed $z^{b-a}=-a d_2/(b d_3)$ and $z^a=-b d_1/((b-a)d_2)$. The coprimality makes these equations compatible precisely at the displayed value, with a unique double root. In the Laurent ring over the ratio field, the positive row thus branches on
\[
 T_j=C_j,\quad T_j=t_{2j}^b/(t_{1j}^{b-a}t_{3j}^a),\qquad
 C_j=K_{a,b}(1-r_{1j})^{b-a}(1-r_{3j})^a/(1-r_{2j})^b .
\]
The character $T_j$ is primitive, so this is a prime divisor. It is a simple branch since varying $v$ at fixed $u$ moves transversely and the nonzero critical point is simple. The opposite row has its corresponding divisor at
$T_j=r_{1j}^{b-a}r_{3j}^a/(C_j r_{2j}^b)$, a different function, for instance by valuation at $r_{2j}=1$. The three directions give pairwise nonparallel characters. The other polynomials have unit outer coefficients and simple roots at the generic point of each chosen divisor. In a strict henselian neighborhood the simple roots lift individually.
The remaining quadratic factor has discriminant of order one by
the transverse simple branch, hence gives one transposition.
The other rows split into linear factors over the same ring.
Thus the joint group contains a transposition supported on just that row. Each row projection is $S_b$, and conjugation gives the product $S_b^6$. In particular the generic incidence of one parameter root per row is integral.

\paragraph{Components.}
Outside vanishing of a whole row the projection to pairs has finite fibers. Vanishing of a whole row requires all three ratios in its direction to equal one, costing three dimensions and freeing just two parameters for that direction and its opposite. Vanishing in two directions implies $x=x'$. Thus outside the diagonal no extra component of dimension twelve can arise over a proper subset of pair space. The generic degree twelve guarantees pairs over the generic $(c,y)$, and all components dominating $(c,y)$ must have dimension twelve. The unique dominant component means double transitivity, by the correspondence between irreducible components of the generic pair space and orbits on pairs of distinct sheets.

\paragraph{Two equal slots.}
After row scaling and a nonzero power substitution it suffices to take $(1,1,c_i)$. On a component dominating $(c,y)$ the first solution $x$ is generic, since $x,c$ determine $y$ and there are twelve independent parameters. We may thus assume $t_{1j}+t_{2j}\ne0$ in all three directions. The equations now read $d_{1i}+d_{2i}+c_i d_{3i}=0$. If no $d_{3i}$ vanishes, the parameters are uniquely determined and the incidence is an open subset of pair space. If $d_{3i}=0$ for one direction, the third entries agree there and both the sums and reciprocal sums of the other two entries agree. The nonzero sum determines the product from the reciprocal sum, hence their unordered pair agrees. This costs three dimensions for two free parameters, as before. If this happens for two directions the third slot agrees throughout. All three unordered pairs must then agree. A partial interchange would require $\prod_{j\in J} t_{1j}/t_{2j}=1$ for a proper nonempty subset $J$, impossible at a generic $x$. Thus the two solutions agree on the quotient. Excluding equal quotient sheets leaves exactly one dominant component by the same dimension argument. Passing from ordered representatives to quotient pairs preserves transitivity. For three equal slots, degree two and the fold suffice.

\paragraph{Returning to the original parameters.}
For each reduced single description the group over the
parameter and target field acts doubly transitively. The
subgroup after algebraically closing the parameter field is
normal and contains a fold transposition. Its conjugates
under the former group give every transposition, so this
subgroup is symmetric. Taking powers of the independent
parameters is a finite dominant substitution, hence preserves
the algebraic closure of the parameter field. This proves full
projection for each original description separately. In the
joint group the restrictions onto these splitting fields are
surjective. Conjugating each private fold now generates a
whole symmetric group supported on its own factor. This order
of argument avoids assuming that unrelated power substitutions
can be made simultaneously.

\paragraph{Descent to finite fields.}
To make the exceptional set uniform, take the split equations over $\mathbb Z$ with the six invertible parameters. Over a nonempty open of the combined parameter and target space each ordered map is finite \'etale of degree twelve with the repeated-slot permutations free. Such an open follows by generic finiteness and separability, shrinking to remove diagonals. Invert six so that the finite free actions have finite \'etale quotients there. Form the finite \'etale space listing every quotient sheet once in order, simultaneously for all descriptions, by taking fiber products and removing diagonals. Over the algebraic closure of the generic parameter field this space is irreducible over the target open. Indeed the full product group just proved acts transitively on the joint orderings, and the base is normal and integral.

Take the parameter base to be the six-dimensional split torus
over $\mathbb Z[1/6]$. Shrink the combined open to a nonempty
principal open $f\ne0$. A nonzero coefficient of $f$, viewed as
a polynomial in the target coordinates after clearing monomials,
remains nonzero on a parameter open. Over that open every
geometric parameter fiber thus has a nonempty integral target open.

The list space is of finite presentation over this integral
parameter base. Its geometric generic fiber is irreducible by
the ordering argument above. By \cite[Tag 0559]{Stacks}, shrinking
the base again makes each geometric fiber irreducible. The list
space remains finite \'etale over the corresponding target open.
Hence the specialized geometric group acts transitively on all
joint orderings. On each surviving fiber, the descriptions remain
labeled and each quotient cover is finite \'etale of its stated
degree. Monodromy therefore acts separately on these sheet sets,
faithfully in their product action by definition. The product of
their symmetric groups acts freely and transitively on the joint
orderings. Transitivity forces our subgroup to have the order of
that product. This argument compares permutations on the fiber
itself and requires no identification of fundamental groups of
different fibers.

Choose a principal parameter open inside the last open, also
requiring the pole labels to be distinct. Clearing denominators
and Laurent monomials gives one nonzero integral polynomial
of degree bounded in terms of $I$. Its zero set contains the
exceptional parameters after exclusion of finitely many primes.

For an actual element $g$ the split parameters are its six conjugates. In any prime-field basis the change from the six coordinates of $g$ to the embedding coordinates is invertible over the algebraic closure by separability. Thus the polynomial remains nonzero with the same degree. All constants here can depend on the fixed exponents. This does not give a uniform assertion for a growing set or for exponents chosen anew with the prime. The elementary polynomial zero bound gives $O(p^5)$ exceptional elements even though its coefficients need not lie in the prime field.

Finally each description and its quotient are defined over $\F_p$. On the quotient sheets the arithmetic group lies in the same product, so a Frobenius coset projects uniformly onto the whole product. Distinct slots need no quotient, giving the exact leading term for the ten sums by Section~\ref{count}. Avoidance on every quotient suffices for ordered avoidance. Conversely an ordered miss for the whole list requires avoiding all distinct-slot descriptions. This gives the two bounds.
\end{proof}

The exceptional-set estimate does not decide the group for a specified primitive element. The next section determines the action inside the repeated-slot orbits for generic ratios.

\section{The ordered fibers and the exact generic omission law}
\label{ordered}
The fold used above interchanges two entire orbits of orderings. A different degeneration, in which two summands go to infinity together, detects a permutation \emph{within} one orbit. We use the former to vary the orbits independently and the latter to measure one sign per repeated description.

\begin{thm}\label{full}
Fix $k\ge3$ distinct integer exponents $I$ as in Theorem~\ref{prog}.
For all sufficiently large primes $p$, outside $O_I(p^5)$ choices
of $g\in\F_{p^6}^*$, the joint geometric and arithmetic groups on
ordered sheets of the zero-offset descriptions are both
\[
 S_{12}^{\binom{k}{3}}\ \times\
 (C_2\wr S_6)^{k(k-1)}\ \times\ (S_3\wr S_2)^k,
\]
where the base acts regularly inside each block. In particular the leading coefficient for all zero-offset descriptions is
\[
 \boxed{\displaystyle
 \rho=D_{12}^{\binom{k}{3}}
        \left(\frac{27949}{46080}\right)^{k(k-1)}
        \left(\frac{61}{72}\right)^k.}
\]
For $k=5$ this is approximately $8.99742\cdot10^{-10}$.
\end{thm}

\begin{proof}
Work first over the algebraic closure of the characteristic-zero parameter field. The six split parameters are algebraically independent before this closure. In a description with a repeated pair, the six blocks each have size two. In a pure description, the two blocks each have size six. Slot permutations act freely within each block. Their centralizer is the displayed wreath product on that description, as one sees by choosing one ordering per block. For $H_0=C_2$ or $S_3$ and $b=6$ or $2$, respectively, there is a character
\[
 \epsilon((h_1,\ldots,h_b),\pi)=\prod_{\nu=1}^b\operatorname{sgn}(h_\nu).
\]
Here $C_2$ is identified with $S_2$. The product is unchanged by a new choice of orderings. For a cycle of $\pi$, its contribution is the sign of the return permutation in $H_0$ after a full circuit.

\paragraph{1. A boundary divisor for each repeated description.}
Write a slot of label $i$ as
\[
 (a_i x,b_i y,c_i/(xy),d_i/x,f_i/y,j_i xy),
 \qquad (a_i,b_i,c_i,d_i,f_i,j_i)=(a,b,c,d,f,j)^i
\]
with coordinatewise powers. Denote the six target coordinates by $(X,Y,Z,U,V,W)$. Fix the labels $(e,e,l)$, allowing $l=e$. Put
\[
 \alpha_l=b_l a_l/j_l,\qquad \beta_l=f_l j_l/a_l.
\]
On the target torus consider the divisor given by
\[
  (Y-\alpha_l W/X)(V-\beta_l X/W)=4 b_e f_e.             \tag{$\Delta_\infty$}
\]
It is irreducible, since it solves for $V$ on the open where the first factor is nonzero, and the complement on the divisor is empty. Its five independent parameters may be taken to be $X,W,Y,U,Z$.

The boundary divisor $\Delta_\infty$ is distinct from the dense-normal
fold of Section~3. We now classify \emph{all} escaping ordered
sheets above its geometric generic point. Here all six outputs are units, in contrast to the simple poles
of Section~6. In a column of $x,y,(xy)^{-1}$ a strictly positive
maximum and a strictly negative minimum would both have to
repeat. Thus each column has weakly constant sign. After permuting
columns and possibly inverting simultaneously, a nonzero array
has rows $(a_s,b_s,-a_s-b_s)$ with $a_s,b_s\ge0$. Write
$A=\max_s a_s$, $B=\max_s b_s$. Each maximum occurs at least
twice, so some row attains both. The minimum $-A-B$ is strictly
negative and must occur twice. Both those rows then attain both
maxima. If both are positive, the remaining slot alone supplies three opposite target coordinates, all nonzero. They obey a binomial relation, one coordinate being a constant times the product of the other two. This is impossible on $\Delta_\infty$: every three target coordinates there are algebraically independent. For a direct check, the Laurent equation $\Delta_\infty$ has positive
exponent width in each of $X,W,Y,V$. Width in one variable
means the largest exponent minus the smallest. It is additive
under multiplication over a domain. Every nonzero relation on
the divisor is a multiple of that equation, so must involve all
four variables. The other coordinates $U,Z$ are free.

Thus only one positive and one negative column occur. In coordinates with $x$ tending to zero and $y$ a unit in the two escaping rows, the third slot is a unit row, as the targets $X,W$ are nonzero. Call its label $l'$. Its residues in the source are $L=X/a_{l'}$ and $M=a_{l'}W/(j_{l'}X)$. If the escaping labels are $i,k'$, cancellation in $U,Z$ gives, on leading units,
\[
 x_2/x_1=-d_{k'}/d_i,\qquad
 R=y_2/y_1=d_i c_{k'}/(d_{k'}c_i).
\]
Consequently
\[
 (Y-\alpha_{l'}W/X)(V-\beta_{l'}X/W)
       =(b_i+b_{k'}R)(f_i+f_{k'}/R).                    \tag{C}
\]
Here ratios in the cancellation equations are taken in the
residue field after stripping their common valuation. In any
permuted or inverted chart the same elimination yields a
nonzero Laurent relation involving only the four coordinates
without cancelled poles. The coefficient of the product of
the two unit-column outputs is one. By the width argument the
missing coordinates must be $U,Z$ in the original names.
Since $U$ records $1/x$ and $Z$ records $1/(xy)$, this means
$x$ tends to zero and $y$ is a unit. We can consequently use
(C) in the original names, independently of the chart used
to find the two escaping rows.

For clarity, solve both equations for $V$ over the field of
$X,W$ as functions of $Y$. The unique finite pole determines
$\alpha_l$, the value at infinity determines $\beta_l$, and
the residue determines the right side. These comparisons give $l'=l$ by independence of the parameters. Comparing the right sides next gives $i=k'=e$: the terms $b^i f^i$ and $b^{k'} f^{k'}$ occur with positive coefficients and cannot cancel in the Laurent ring. This argument includes exponent zero and negative exponents. It excludes every other description from escaping over $\Delta_\infty$.

\paragraph{2. The local map.}
Divide each target coordinate by its coefficient in slot $e$, retaining the same letters. Write the remaining slot as $(A L,B M,C/(LM),D_{\rm loc}/L,F/M,JLM)$ with the rescaled coefficients. Set
\[
 u=U-D_{\rm loc}/L,\quad z=Z-C/(LM),\quad t=x_1,\quad s=(y_1+y_2)/2.
\]
The two pole equations solve exactly as
\[
       x_2=\frac{t}{ut-1},\qquad
       y_2=y_1\frac{1-ut}{1-zy_1t}.
\]
At $t=0$ the second formula gives $y_2=y_1=s$. The defining equation for $s$ has derivative one in $y_1$ there. All denominators are units after the indicated cancellations. At $t=0$ the equations
\[
      X=AL,\quad W=JLM,\quad Y=2s+BM,\quad
      U=u+D_{\rm loc}/L,\quad Z=z+C/(LM)
\]
have a unique solution with $L,M,s$ nonzero and triangular invertible Jacobian in $L,M,s,u,z$. Thus with these five targets fixed the completed chart has just one parameter $t$. Conversely every escaping sheet for this choice of singleton lies in this chart: the two pole equations force the displayed formulas and the five residual equations force its centre.

To compute the transverse order, the expansions before varying $L,M,s$ are
\[
\begin{aligned}
 x_1+x_2&=-ut^2+O(t^3),&
 y_1-s&=s(u-zs)t/2+O(t^2),\\
 x_1y_1+x_2y_2&=-zs^2t^2+O(t^3),&
 1/y_1+1/y_2&=2/s+(u-zs)^2t^2/(2s)+O(t^3).
\end{aligned}
\]
Keeping $X,W,Y$ fixed makes the variations of $L,M,s$ start in order two, with quadratic coefficients linear in the central values $u_0,z_0$. Writing subscripts $2$ for these quadratic coefficients gives
\[
 L_2=u_0/A,\qquad
 M_2=(z_0s_0^2/J-M_0L_2)/L_0,\qquad
 s_2=-BM_2/2 .
\]
Consequently in the last output the quadratic coefficient is
\[
 [t^2]V=\frac{(u_0-z_0s_0)^2}{2s_0}
           +\left(\frac B{s_0^2}-\frac F{M_0^2}\right)M_2 .
\]

At the generic point this is nonzero: $U,Z$ are free on $\Delta_\infty$, and the coefficient of $u_0^2$ is $1/(2s_0)$ since $M_2$ is linear. The linear coefficient vanishes. The completed transverse map is therefore a simple quadratic branch. In particular the two lifts are exchanged by swapping the escaping slots, which sends $t$ to $-t+O(t^2)$.

This qualification is essential. On the special locus
$u_0=z_0=0$, fix $L,M,s$ at their central values and take
$(x_1,y_1)=(t,s)$ and $(x_2,y_2)=(-t,s)$. For every $t\ne0$
the escaping pair contributes $(0,2s,0,0,2/s,0)$ in the order
$(X,Y,Z,U,V,W)$. Thus even finiteness of the fibre can fail
there. The two constraints on $U,Z$ exclude this locus at the
generic point of $\Delta_\infty$.

More explicitly, let $K_0$ be an algebraic closure of the
field of the five independent outputs over the parameter field.
Write $V_0$ for the value on $\Delta_\infty$ after rescaling. We can work
over $K_0((q))$, with $V=V_0+q$, since $\Delta_\infty$ is linear in $V$
with unit leading coefficient at its generic point. The transverse parameter $V-V_0$ then maps to $t^2$
times a unit in the one-variable completed ring. Taking its
square root after factoring out $t^2$ gives a formal parameter
with square $V-V_0$. The two embeddings both have $t\ne0$
over the punctured trait and hence solve the original equations.
Conversely any escaping valuation has the stated centre and
satisfies the same implicit equations with unit denominators,
so uniqueness of their formal solution leaves no other lifts.
This also covers a lift defined only over a ramified extension.
In its complete valuation ring the scaled pole equations and
the five output equations have the same invertible residual
Jacobian in the auxiliary variables. Substitution of its
positive-valuation $t$ into the formal solution gives the unique
lift for this $t$. The remaining equation is a square in a
new parameter with invertible linear coefficient.

\paragraph{3. Reading the internal signs.}
For a repeated pair there is one choice of singleton position and hence one such exchange. For a pure description there are three singleton positions, giving six sheets in a single free orbit under the slot group. Inertia acts on that orbit by a regular transposition of $S_3$, whose sign in $S_3$ is negative.

Choose a single automorphism of an algebraic closure of
$K_0((q))$ over $K_0((q))$ sending $\sqrt q$ to $-\sqrt q$.
It preserves the valuation by completeness and acts trivially
on the residue field since $K_0$ is algebraically closed.
Restriction to the joint splitting field gives an element
$\sigma$ of geometric monodromy. This argument requires no
assumption that other sheets are unramified at $\Delta_\infty$.

For any finite sheet $x$, let $d$ be the length of its block
cycle. Then $\sigma^d x=\pi x$ for some equal-slot permutation
$\pi$. Reducing gives $\bar x=\pi\bar x$. Each equal-slot
diagonal has image closure of dimension at most four and
cannot contain the generic point of $\Delta_\infty$. Hence $\pi=1$.
In particular even a nontrivial cycle of finite blocks
contributes positive internal sign. Finite and escaping
sheets cannot mix since valuations are preserved. In the
pure description the one remaining block is finite and
fixed, with trivial internal action. All other descriptions
have only finite sheets. Thus $\sigma$ has negative internal
sign on exactly the chosen description.

\paragraph{4. Isolating the kernels.}
Section~4 supplies, on each description separately, an element exchanging two blocks, using inverse identifications between them and fixing all other ordered sheets. Indeed all sheets off the selected folds are unramified there, including on the other descriptions. For any desired pair of blocks, the quotient result in
Theorem~\ref{prog} supplies a permutation sending the original
pair to it. Choose any lift to the joint ordered group. The
lift itself may act on other descriptions. In its conjugate of
the exchange those other actions cancel, since the exchange
is the identity on them. The conjugate remains an involution
and therefore uses inverse bijections on the new pair. Select exchanges along a spanning tree of the blocks, labeling successive blocks via those exchanges. In these labels the group contains an independently supported copy of the ordinary block permutation group for every description. This already finishes distinct slots.
In detail, root the tree at one block, choose an ordering there
and transport it to each child by the edge involution. There is
a unique path to every child. The exchanges commute with the
slot group, so in these coordinates they preserve each internal
label and have no action off the two incident blocks. Tree
edges generate all permutations of the blocks. This constructs
a subgroup on ordered sheets, stronger than surjectivity on
the quotient.

For a repeated pair, multiply the inertia element from step 3 by block permutations to clear its block actions. Its component on the chosen description is a binary vector of odd weight in six positions. There are two positions with different bits. Commuting with their isolated exchange gives an isolated flip of just those two bits. Conjugation generates all even vectors.

For a pure description the boundary element acts there as $(\tau,1)$ for a transposition $\tau$. Its commutator with the isolated block swap gives an isolated $(\tau,\tau)$. The stabilizer of the first block induces the whole regular $S_3$ there, since the ordered source is irreducible and the block stabilizer is transitive on that block. Conjugate the isolated element by such a stabilizer to change its first transposition to a different one. Commuting the result with the boundary element gives an isolated three-cycle on the first block alone. Swapping blocks gives the second. Together with $(\tau,\tau)$ these generate all pairs with equal signs.

More precisely the independently supported groups just
constructed contain the kernel of the internal sign in each
factor. For a pair this is the even flip space extended by
$S_6$. For a pure description the two alternating groups and
one pair of transpositions have order $3^2\cdot2=18$ together,
and the block swap doubles this to $36$. The sign is taken in
the slot group in both cases.
In the pure case the external components of the boundary
element need not be trivial. The commutator with a separately
supported element has trivial external components because
each external commutator has an identity entry. The elements from step 3 map onto the individual sign coordinates. Given any element of the proposed product, first match its
vector of signs by multiplying these elements. The remaining
factor belongs to the product of the separately supported
kernels already constructed. This proves the full product.

\paragraph{5. Specialization and counting.}
For clarity, the spreading argument in Theorem~\ref{prog} now uses the space of orderings of the blocks with one distinguished ordered representative per block. Over the common finite \'etale open this is a torsor for the displayed product: the slot group acts freely, and the remaining orderings are determined by its action. To see what this tests, the choices for one description
number $b!\,|H_0|^b$ (with $H_0$ trivial for distinct slots).
They constitute a free transitive set for the ambient wreath
product. A subgroup is transitive on this set only if it is
the entire product, and the same observation applies jointly.
The geometric generic fiber over parameter space is irreducible
by the product just proved. On every surviving fiber the equal-slot permutations are defined
over the target and still act freely. Their centralizer on each
sheet set is the corresponding wreath product. These centralizers
supply the required upper bound on each specialized geometric
group. The same geometric irreducibility and polynomial deletion
argument as in Section~\ref{exponents} gives $O_I(p^5)$ exceptional ratios. Slot permutations commute with arithmetic monodromy, so the arithmetic upper bound equals the geometric product.

For $b$ blocks of regular size $a$, a specified collection of $i$ blocks all give ordered fixed points with probability $(b-i)!/(b!a^i)$. Inclusion--exclusion gives omission probability $\sum_{i=0}^b(-1/a)^i/i!$. Taking $(a,b)=(1,12),(2,6),(6,2)$ and multiplying proves the formula.
\end{proof}

\paragraph{A distributional consequence.}
The same calculation gives the full limiting probability generating polynomial for the number of \emph{ordered} representations from the union. A fixed block contributes six ordered representations after all placements of the coset labels are restored. In fact a block with stabilizing Frobenius has either zero or $a$ fixed orderings and there are $6/a$ placements. Outside the exceptional target locus the polynomial is therefore obtained by replacing each factor above by
\[
                 \sum_{i=0}^b\frac{(z^6-1)^i}{a^i i!}.
\]
The coefficients have errors $O_I(p^{-1/2})$ for empirical probabilities by the same fixed-degree counting argument as in Section~\ref{count}, expanding in falling factorials of the ordered fixed-point counts. This gives no assertion about high moments on the exceptional locus.

\section{Energy and finite comparisons}
Put $N=p^6$. If $x,y\in H$ then $x+y=s\ne0$ since $h$ is odd. Also $s^{p^3}=s/(xy)$, so the unordered pair is determined by $s$. The pair energy is $2h^2-h$. For a nonzero frequency the trace functional on the split torus has exactly the six hexagon monomials above with nonzero coefficients. Each vertex is primitive and consecutive vertices form a lattice basis. Thus the face logarithmic derivative equations have no common zero. By Denef and Loeser \cite[Theorem 1.3]{DL}, over the splitting field the geometric compactly supported cohomology of the associated additive character sheaf is supported in degree two, with dimension six (twice the area) and pure weight two since the origin is interior. With the character lifted by trace this computes the sixth power of prime-field Frobenius. Hence its eigenvalues before the sixth power have modulus $p$, giving Fourier bound $6p$ by the trace formula. Separating frequency zero and applying that bound to two of the six factors gives
\[
 E_3(H)\le h^6/N+36p^2(2h^2-h)\le73N.
\]
The Fourier sixth-norm union inequality gives $73k^6N$ for $k$ translated cosets. Conversely distinct multiplicative cosets without offsets have size $kh$, so covering forces $E_3\gg N(\log p)^2$ by Cauchy--Schwarz.

\begin{center}
\begin{tabular}{rrrrr}
\toprule
$p$&$N$&ten distinct sums&all sums&scalar multiples\\\midrule
5&15\,625&1&0&---\\
7&117\,649&259&1&129\\
11&1\,771\,561&556&0&0\\
13&4\,826\,809&1\,571&1&0\\
17&24\,137\,569&6\,007&0&0\\
19&47\,045\,881&10\,291&1&1\\
23&148\,035\,889&22\,816&0&2\,028\\\bottomrule
\end{tabular}
\end{center}
Entries count omitted elements. The first two counts use $1,g,\ldots,g^4$ with the same $g$ as in \texttt{distinct.cpp}. The first uses only triples of distinct cosets and the second allows repetitions. The last uses $1,2,3,4,5$ in the prime field with repetitions. Each count of one means that only the zero element is missing. For the ten distinct sums at $p=23$ one loses zero and $45$ nonzero orbits of $507$ elements each. Repeated slots fill them all. These data are reproduced from the computational supplement and carry no asymptotic implication. For comparison, $23^6\cdot3^{-35}<10^{-8}$. Theorem~\ref{full} gives a generic main term, with no effective accuracy claimed at these primes.

\paragraph{Comparing finite fields with the limit.}
There are $h^3$ ordered inputs to one addition map. The mean number of inputs over a uniform target is exactly $u_p=h^3/p^6=(1-1/p+1/p^2)^3$. To gauge the size of this correction, replace the argument one in the degree-twelve derangement polynomial by $u_p$. The comparison columns below use
\[
 D_{12}(u_p)=\sum_{j=0}^{12}(-u_p)^j/j!\quad\text{and}\quad D_{12}(u_p)^{10}.
\]
The mean alone does not determine higher factorial moments. These entries are heuristic benchmarks for the observed fractions, with no claim of a finite error bound.

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & One observed & One model & Ten observed & Ten model\\\midrule
5 & 0.540352 & 0.552830 & $6.400\cdot10^{-5}$ & $2.666\cdot10^{-3}$\\
7 & 0.504390 & 0.508750 & $2.201\cdot10^{-3}$ & $1.162\cdot10^{-3}$\\
11 & 0.459023 & 0.462092 & $3.138\cdot10^{-4}$ & $4.439\cdot10^{-4}$\\
13 & 0.443989 & 0.448543 & $3.255\cdot10^{-4}$ & $3.296\cdot10^{-4}$\\
17 & 0.430680 & 0.430445 & $2.489\cdot10^{-4}$ & $2.184\cdot10^{-4}$\\
19 & 0.423126 & 0.424115 & $2.187\cdot10^{-4}$ & $1.883\cdot10^{-4}$\\
23 & 0.412225 & 0.414637 & $1.541\cdot10^{-4}$ & $1.502\cdot10^{-4}$\\
\bottomrule
\end{tabular}
\end{center}
At $p=23$ the ten-description prediction is within three percent of the observed fraction. At $p=7$ the observation is about $1.89$ times the prediction. The largest relative departure is at $p=5$, where the model predicts about $41.7$ missed targets and only zero is missing. Nonzero omissions occur in entire $H$-orbits, so independent target trials would misrepresent the fluctuations.

\section{Correlated choices on the individual columns}
The preceding obstruction uses a bounded common alphabet of cosets. Now put a fixed nonempty pattern $\mathcal P\subset\F_p^*$ of size $k$ on each column, multiplied by a column-specific scalar $R_x$. Thus
\[
                A=\{R_x d x:x\in H,\ d\in \mathcal P\}.
\]
Within one column all ratios are prescribed. Across columns we first use independent uniform multipliers, then give a construction with limited independence. We treat $k^3\le C\log p$ with fixed $C$. The input estimates from the companion coding paper \cite[Sections 2, 7 and 10]{Code} are recalled in the proof. A derivation is included in the
supplement as \texttt{Incidence.pdf}. Only the column argument
uses these estimates.

\begin{thm}\label{scalar}
Choose the $R_x$ independently and uniformly from $\F_p^*$.
Let $Y\subset K^*$ have fixed bounded size. Group its targets by their one-dimensional $\F_p$-subspaces. In each occupied line write the targets as $s y_j$, $s\in S_j\subset\F_p^*$, for a representative $y_j$. Put
\[
  L_j=\bigl|\{(s/d_1,s/d_2,s/d_3):
              s\in S_j,\ d_1,d_2,d_3\in\mathcal P\}\bigr|.
\]
The same $s$ is used in all three coordinates. A triple that
occurs for several values of $s$ is counted only once.
Uniformly over patterns and targets,
\[
          \Pr(Y\cap 3A=\varnothing)
                    =(1+o(1))\exp\big(-\textstyle\sum_j L_j/6\big).
\]
For any fixed bound on $|Y|$ the same law holds with just $O_C((\log p)^2)$ random bits, with a constant also depending on that bound.
\end{thm}
For example a pair $y,ty$ has exponent $-(2k^3-|\mathcal P\cap t\mathcal P|^3)/6$. The one-target law is independent of the pattern. For the next
conclusion use the guarantee for at least two targets. If $Z$ counts
missed nonzero targets, the absolute variance of $Z/(p^6-1)$ tends
to zero. Indeed the $O(p^7)$ pairs on a common line contribute
$O(p^{-5})$ to this variance and the other pairs have covariance
$o(1)$ uniformly. For fixed $k$ the missed fraction therefore
converges in probability to $e^{-k^3/6}>0$. We make no assertion
of relative concentration when the mean tends to zero.

\begin{proof}
\emph{1. Witnesses.}
Use independent triples of columns, meaning linear independence over $\F_p$. Each $y_j$ has $p^3/6+O(p^{5/2})$ such unordered supports, with unique nonzero coefficients. At most $p$ use any given column. A pair of columns has at most two independent completions for one target. Each nonzero residual target has at most three unordered two-column representations on distinct columns. For the derivations in \texttt{Incidence.pdf}, see
\emph{Two columns} for the rank-two bound and \emph{Supports and
codegrees} for the support count and completion bound, following
\cite{Code}.
To distinguish the two counts, the degree with coefficients
has maximum $p$ and total absolute deviation from $p/2$ of
order $O(h\sqrt p+p^2)$. Removing the possible dependent
support costs at most $3p$ in degree sum. Dividing the resulting
sum by three gives the support count. A pair in an independent
representation spans a three-dimensional vector space with
the target. Its projective plane contains at most four columns
by \cite[Section 10]{Code}, of which two are already used. For the last bound the rank-two lift has at most three possible scalar diagonals, and the two directions are determined by the rank-two pencil for each diagonal.

On each support, choose an ordering once. If its coefficients for $y_j$ are $b_i$, then hitting some $s y_j$ requires one of exactly $L_j$ assignments to the three multipliers, given by the three coordinates of a triple counted by $L_j$ multiplied by $b_i$. Call each assignment a witness. Merge identical witnesses on the same support. Common witnesses between different lines cost $O_{|Y|}(p k^5)$ in number. Indeed if targets $y,y'$ on different lines share a witness then the ratio of their first coefficients is $t\in \mathcal P/\mathcal P$. Subtraction gives a representation of $y'-ty$ on at most two columns. With both remaining coefficients nonzero there are at most three pairs and at most two completions per pair. With one nonzero coefficient there is a single prescribed column, with at most $p$ supporting triples. Thus the safe bound in both cases is $O_{|Y|}(p k^5)$, which we use throughout. Each witness has probability $(p-1)^{-3}$, so the sum of their probabilities is
\[
                     \Lambda=\sum_j L_j/6+
 O_{|Y|}\big(k^3p^{-1/2}+k^5p^{-2}\big)=\sum_j L_j/6+o(1).
\]

\paragraph{2. Relative avoidance under independence.}
Make two distinct witnesses adjacent if they use a common column. Write $\beta_{\rm nb}$ for the maximum total probability in a closed neighborhood. Then $\beta_{\rm nb}=O_{|Y|}(k^3/p^2)$. Two adjacent witnesses can both occur only if they agree on the shared multipliers. At a fixed column with prescribed multiplier there are at most $3|Y|k^3$ witnesses: choose one of $k$ atoms and one target, then a residual pair, then the two pattern elements. This uses projective distinctness to exclude zero residuals on two distinct columns. Two distinct compatible neighbors specify at least four column values. Consequently the sum $\Delta$ of joint probabilities over ordered adjacent pairs is $O_{|Y|}(k^6/p)$.

Here are the conditioning details. For a witness event $F_i$ and an index set $I$ excluding $i$, let $Q_I$ denote avoidance. Remove the neighbors of $i$ from $I$ to form $T$. By induction on $|I|$ each removed event has conditional probability at most twice its unconditional probability given $Q_T$. Independence from $Q_T$ now bounds $\Pr(F_i\mid Q_I)$ by $\Pr(F_i)/(1-2\beta_{\rm nb})$. The same induction gives positivity. For a lower bound subtract from $\Pr(F_i)$ the conditional probabilities of $F_i\cap F_j$ given $Q_T$ for the removed $j$. Each is at most $\Pr(F_i\cap F_j)/(1-2\beta_{\rm nb})$ by first deleting the neighbors of $j$ in $T$. Summing logarithms with $I$ the preceding events gives
\[
                    \log\Pr(\text{no witness})=-\Lambda+O(\beta_{\rm nb}\Lambda+\Delta).
\]

For a fixed nonzero target there is at most one dependent three-column support with at most $p$ coefficient choices \cite[Section 10]{Code}. Its probability is $O(k^3/p^2)$. For a hit on one column the multiplier belongs to a prescribed set of at most $k^3$ possibilities; for two columns with nonzero net terms use the two-column bound and at most $O(k^3)$ choices of pattern elements. When a doubled term cancels we use the necessary event
that the other atom occurs, with probability at most $k/(p-1)$.
We do not test for a cancelling pair somewhere else. This
enlargement is allowed because only an upper bound on additional
hits is needed. In total the extra events have probability sum $O_{|Y|}(k^3/p)$, and each can be expressed using at most three specified columns. Conditioning on witness avoidance multiplies each upper bound by at most $(1-6\beta_{\rm nb}')^{-1}$, where $\beta_{\rm nb}'=O_{|Y|}(k^3/p^2)$ bounds the probability sum through any one column. This follows by removing touching witnesses as before.

\paragraph{3. Limited independence.}
We use the standard transfer by truncated inclusion--exclusion
under limited independence, as in the minwise hashing discussion
of P\u{a}tra\c{s}cu and Thorup \cite{PT}. Here the additional task
is to control the truncation error relative to a small avoidance
probability for overlapping witnesses. For each column use the value at a distinct index of a uniform random polynomial of degree below $\ell$ over $\F_{p^6}$. Convert the six base-field coordinates to an integer in $[0,p^6)$ and reduce it modulo $p-1$, then add one. By interpolation any $\ell$ columns are independent. Every marginal probability is $(1+O(p^{-5}))/(p-1)$. Fully independent copies of these marginals change probabilities of arbitrary events by a factor $1+O(p^{-3})$, by multiplying the individual likelihood ratios over $h$ columns. One may alternatively use a binary field of size between $p^6$ and $2p^6$ with the identical reduction. This gives a fixed binary seed of $O(\ell \log p)$ bits.

We show that $\ell =O_{C,|Y|}(\log p)$ suffices. Work for the moment with fully independent copies of the slightly biased marginals. Let $W$ count active witnesses. For any fixed $J$ we claim
\[
         \sum_{j\le J\log p} 2^j\,\mathbb E\binom Wj
                     \le \exp(2\Lambda+o(1)).
                                                        \tag{D}
\]
Expand into collections of compatible witnesses and split each into connected components in the adjacency graph. We bound the weighted sum over single components, using the weight $2^{\#\text{witnesses}}$ times the probability of their simultaneous occurrence. Singleton components contribute $2\Lambda+o(1)$.

In a larger component start with one witness. While there are unseen columns, choose a touching witness adding at least one new column. This is possible by connectivity, since a chain can be followed to its first new column. With at most $3J\log p$ columns exposed, the prescribed-multiplier bound in step 2 allows at most $O_{J,|Y|}(k^3\log p)$ choices at each discovery. Each costs probability at most $2/p$ conditionally. If there are $\nu\ge1$ discoveries then at most $3+2\nu$ columns have been seen. Given these multipliers, each column belongs to at most $3|Y|k$ active witnesses, since with the column values already fixed, the target, atom and residual pair determine the witness. Hence summing the weights of all possible subcollections on the discovered columns costs at most $3^{3|Y|k(3+2\nu)}$. There is no larger component with zero discoveries, since identical witnesses were merged. For $\nu$ discoveries, charge a factor of two for the starting
witness and for each discovery, then sum over any remaining
witnesses on the exposed columns. The latter summation may
overcount the chosen witnesses, which only increases the bound.
Thus the nonsingleton contribution is at most
\[
 (\Lambda+o(1))\sum_{\nu\ge1}
       2^{1+\nu}\left(\frac{C_{J,|Y|} k^3\log p}{p}\right)^\nu
                       3^{3|Y|k(3+2\nu)}=o(1).
\]
Only $\nu\le J\log p$ is needed in the exploration. Extending
the numerical majorant to infinity is valid because the ratio
is $p^{-1+o(1)}$ and $\Lambda=O(\log p)$.

Different components use disjoint columns. Dropping their disjointness restriction in the sum of products and dividing by the factorial of their number gives (D).

Take consecutive Bonferroni truncations near $J\log p$. Their gap is at most $2^{-\lfloor J\log p\rfloor+1}\exp(2\Lambda+o(1))$, which is $O(p^{-A})$ for any prescribed fixed $A$ by choosing $J$ large enough. For example,
$2\Lambda\le (C|Y|/3)\log p+o(1)$, so it suffices to take
$J\log 2>A+C|Y|/3$. The same gap bound applies after multiplying the avoidance indicator by any extra event from step 2, since the gap is bounded by the same nonnegative factorial moment. All truncated expressions agree with the limited-independence law when $\ell \ge3\lceil J\log p\rceil+6$. There are only polynomially many extra events, so choose $A$ to absorb their number and the reciprocal of $\exp(-\Lambda)$. The upper and lower bounds of step 2 now transfer with relative error $o(1)$.
\end{proof}

\begin{cor}[Clustering of omissions]
In the independent multiplier model put $b=|\{t\in\F_p^*:t\mathcal P=\mathcal P\}|$ and let $Z$ count nonzero omitted elements. If $(p^6-1)e^{-k^3/6}/b\to\lambda<\infty$, then $Z/b$ tends in law to a Poisson variable of mean $\lambda$. At fixed positive $\lambda$, the centering is $k^3=36\log p-6\log b-6\log\lambda+o(1)$, whenever the parameters allow this limit.
\end{cor}
\begin{proof}
Omissions come in whole stabilizer orbits. For the factorial moment of order $j$ use one representative from each orbit. Join two entries of an ordered list of distinct representatives if their ratio belongs to $\mathcal P/\mathcal P$. Lists without edges give the predicted limit by Theorem~\ref{scalar}, as their number is asymptotic to $((p^6-1)/b)^j$. If there are $c<j$ components, the count is at most $O_j(((p^6-1)/b)^c k^{2(j-c)})$, by choosing a root per component and a spanning forest. Different components have disjoint witness cubes on a common line. A nonsingleton component has union size at least $2k^3-(k-1)^3$ since the representatives are distinct modulo the stabilizer. Its extra cost is therefore at least $k^3-(k-1)^3$ in the exponent numerator. As $k\to\infty$ the exponential of minus this cost divided by six beats any fixed power of $k$. This proves the factorial moment limit. For $\lambda=0$ the first moment alone suffices.
\end{proof}

\paragraph{Joint omissions at finite primes.}
The script \texttt{torus\_sample.py} uses three degree-three polynomial evaluations over $\F_{p^2}$ as six digits of a multiplier. This experiment is separate from the limited-independence guarantee above. The first count is the number of nonzero omitted targets. The second counts nonzero $y$ for which both $y$ and $2y$ are omitted. We divide it by $p^6-1$ to obtain the observed fraction.

For these two targets the two Cartesian cubes overlap in
$|\mathcal P\cap 2\mathcal P|^3$ points. With $u_p=(1-1/p+1/p^2)^3$ as in Section~9, we compare the observed fraction with
\[
 L=2|\mathcal P|^3-|\mathcal P\cap 2\mathcal P|^3,\qquad b_p(\mathcal P)=\exp(-u_p L/6).
\]
For the three patterns in table order $L$ equals $16$, $15$ and $120$.
Theorem~\ref{scalar} gives the limiting expression $\exp(-L/6)$ under its hypotheses. The factor $u_p$ is a finite-size heuristic. The counts use rounded Fourier convolution.

\begin{center}\small
\begin{tabular}{@{}rlrrrr@{}}\toprule
$p$ & $\mathcal P$ & Misses & Joint misses & Observed & $b_p(\mathcal P)$\\\midrule
13 & $\{-1,1\}$ & 1663066 & 573446 & 0.118804 & 0.117890\\
13 & $\{1,2\}$ & 1643535 & 641287 & 0.132859 & 0.134745\\
13 & $\{-2,-1,1,2\}$ & 1070 & 2 & $4.144\cdot10^{-7}$ & $1.087\cdot10^{-7}$\\
17 & $\{-1,1\}$ & 7849138 & 2558320 & 0.105989 & 0.105628\\
17 & $\{1,2\}$ & 7807068 & 2910490 & 0.120579 & 0.121561\\
17 & $\{-2,-1,1,2\}$ & 3246 & 0 & 0 & $4.768\cdot10^{-8}$\\
\bottomrule
\end{tabular}
\end{center}
For $\mathcal P=\{-1,1\}$ and $p=17$ the prediction differs from the observed fraction by less than $0.0004$. For the four-element pattern at the same prime the model predicts about $1.15$ joint misses. At that scale a change of a single count substantially alters the comparison.

\section*{Data and reproducibility}
The companion archive \texttt{Torus-Supplement.zip}
is intended for the same repository record as this article.
In \texttt{Torus}, the script \texttt{degree.py} gives a separate
mixed-cell count for independent coefficients. Section~6 proves
the degree directly for the constrained coefficients. The files \texttt{distinct.cpp} and
\texttt{torus\_sample.py} concern finite examples. The
\texttt{Columns} directory contains the column tables.
The scripts \texttt{geometry.py} and \texttt{torus\_boundary.py}
in \texttt{Adversarial} check algebraic identities, permutation
counts and specializations. None of the finite tests substitutes
for geometric monodromy.

\section*{Formal verification in Lean}
The supplement \texttt{Torus\_Lean.zip} contains the Lean~4.29.0
sources, build instructions and axiom reports.
In \texttt{Torus.lean}, clearing denominators gives integer valuations.
From the row sums and column cancellation conditions of
Theorem~\ref{twelve}, Lean derives the twelve patterns and checks
the converse for those conditions.
In \texttt{Ordered.lean}, the final group argument in
Theorem~\ref{full} is formalized for a finite family of groups.
It assumes separate lifts of the signs and independently supported
kernels. The construction of these elements by inertia, the lifting
of valuation patterns and the geometric monodromy calculation remain
in the mathematical proof.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.

\end{document}